\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern}
\usepackage[a4paper,margin=2.1cm,top=1.6cm,bottom=1.7cm,footskip=20pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,tikz,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\nca}{\mathrm{nca}}
\newcommand{\inn}{\sqsubseteq}
\newcommand{\hd}[1]{\textbf{#1}\enspace}
\begin{document}
\begin{center}
{\Large\bfseries NCA labels do not need universal trees}\\[4pt]
Noy Rotbart\\
Churney, Copenhagen\quad\texttt{noy@churney.io}\\[2pt]
1 January 2027
\end{center}

\hd{Question.} An NCA labeling scheme for a family of rooted trees labels the nodes of each tree, with distinct labels inside a tree, so that the label of $\nca(u,v)$ is a function of the labels of $u$ and $v$ alone. A \emph{universal tree} contains every tree of the family, one-to-one and with NCAs preserved. A universal tree with $s$ nodes gives a scheme with $s$ labels. Gawrychowski and \L opusza\'nski \cite{GL} note that it is unclear whether every scheme must come from one, and Kuhn, Panagiotou and Su \cite{KPS} ask the same for any given family. The answer is no, and the loss can be polynomial.

\hd{Three trees are enough.} These trees use 7 labels in total. Any two of them give the same answer on every pair of labels they share, so together they form a scheme.

\begin{center}
\begin{tikzpicture}[every node/.style={circle,draw,inner sep=1.3pt,minimum size=14pt,font=\small},level distance=7.5mm,sibling distance=11mm,edge from parent/.style={draw}]
\node (a) {0} child {node {1} child {node {2} child {node {3}}}} child {node {4}};
\node[draw=none] at (-1.25,0) {$A$};
\begin{scope}[xshift=5cm]
\node {0} child {node {1} child {node {2}} child {node {5}}} child {node {6}};
\node[draw=none] at (-1.25,0) {$B$};
\end{scope}
\begin{scope}[xshift=10.4cm]
\node {0} child {node {3}} child {node {4}} child {node {5}} child {node {6}};
\node[draw=none] at (-1.25,0) {$C$};
\end{scope}
\end{tikzpicture}
\end{center}
\vspace{-5pt}

Every universal tree for $A,B,C$ has at least 8 nodes. By $C$, some node has 4 children. By $B$, a second node has 2 children. That forces at least $1+3+1=5$ leaves, so a tree with 7 nodes has only 2 inner nodes, and a path from the root has at most 3 nodes. But $A$ contains a path of 4.

\hd{Why: two trees agree, three do not.} A scheme with $s$ labels is the same thing as labeled trees on $s$ labels in which \emph{any two} trees agree on the labels they share. A universal tree asks that \emph{all} of them agree with one tree. Above, $A$ puts 3 below 1 and $B$ puts 5 below 1, so in one common tree $\nca(3,5)$ would be 1 or below. But $C$ says it is 0. Two trees can always be merged without extra nodes (Lemma \ref{two}), so three is the smallest number with a gap. Kuhn et al.\ \cite{KPS} show where it ends: if any three labels occur together in some tree, the scheme does come from a universal tree.

\hd{One picture for several problems.} A decoder sees two labels at a time. So ask how many labels the rules of the structure tie together.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Labels for & Rules tie together & Best labels against best universal object\\\midrule
parent in a tree & 1 label & equal up to a constant factor \cite{FGNW}\\
adjacency & 2 labels & equal \cite{KNR}\\
NCA & 3 labels & polynomial gap for some families (Theorem \ref{main})\\
distance in trees & 3 or more labels & $\frac14\log^2 n$ against $\frac12\log^2 n$ bits, leading terms \cite{FGNW}\\\bottomrule
\end{tabular}
\end{center}
\vspace{-3pt}

Up to two, the decoder sees every rule, and there is no real gap. From three on, a gap is possible but not forced.

\begin{theorem}\label{main}
For infinitely many $n$ there is a family of $n$-node trees with an NCA scheme using $O(n^{1.046})$ labels, while every universal tree has $\Omega(n^{1.061})$ nodes.
\end{theorem}

\hd{Idea.} Replace each node of one tree by a path of $m$ copies of another, and repeat $k$ times. Labels multiply, giving $7^k m^{k-1}$ for trees of size $5^k m^{k-1}$. For the lower bound, give $A,B,C$ weights $3,3,2$. The trees that fit in a host $H$ then have total weight at most $|H|$. The long paths keep this true at every level, up to a factor $1-5/m$, so a universal tree has at least $8^k(m-5)^{k-1}$ nodes. Take $m=318$.

\hd{All trees on $n$ nodes.} Here the gap is known only for small $n$, by computer: 6 labels against 6 nodes for $n=4$, 9 against 10 for $n=5$, and 12 against 13 for $n=6$. Whether it grows is open.

\vspace{4pt}{\large\bfseries Proofs}\par

\textbf{Notation.} Trees are rooted. $X\inn H$ means that $X$ embeds in $H$, one-to-one and with NCAs preserved. In a forest, nodes of different trees have no NCA, so a tree embeds in a forest only inside one of its trees. $H_v$ is the subtree of $H$ at $v$. A universal tree for a family is a tree $H$ with $X\inn H$ for all $X$ in the family. $A,B,C$ are the three trees drawn above, with the labels shown there.

\begin{lemma}[two trees]\label{two}
If two trees use $s$ labels in total and agree on the labels they share, they have a universal tree with $s$ nodes.
\end{lemma}
\begin{proof}
Let $S$ be the shared labels. If $S=\emptyset$, hang one tree under the root of the other. Otherwise $S$ is closed under NCA in both trees, with the same answers, so the ancestor order on $S$ is the same in both. For $x\in S$, each tree has a (possibly empty) path of private nodes directly above $x$, up to the next shared node or to the root. The paths of shared nodes with the same next shared ancestor $z$ can meet only at $z$, since $S$ is closed under NCA. Above every $x\in S$, put the private path of the second tree on top of that of the first. All other private nodes stay attached where they were. No NCA changes in either tree, and the result has $s$ nodes.
\end{proof}

\begin{lemma}[weights]\label{weights}
Let $y_A=y_B=3$ and $y_C=2$. For every forest $H$, the sum of $y_W$ over the trees $W\in\{A,B,C\}$ with $W\inn H$ is at most $|H|$.
\end{lemma}
\begin{proof}
It is enough to take $H$ a tree. If one of the trees embeds, $|H|\ge5$. If $A$ and $B$ embed, $|H|\ge6$, since they are different trees on 5 nodes. The pairs with $C$ have weight 5. If all three embed, we need $|H|\ge8$. By $C$, some node has at least 4 children. By $B$, a second node has at least 2. So $H$ has at least $1+3+1=5$ leaves. With $|H|\le7$ there would be only 2 inner nodes, and every path down from the root would have at most 3 nodes. But $A$ contains a path of 4 nodes.
\end{proof}

\textbf{The families.} Fix $m\ge2$. For trees $X$ and $W$, let $X\circ W$ be the tree in which each node $t$ of $X$ becomes a \emph{segment} (our term): $m$ copies of $W$, where the root of copy $i+1$ is a child of the root of copy $i$. If $t'$ is a child of $t$ in $X$, the first copy of $t'$ hangs under the root of the \emph{last} copy of $t$. Let $\mathcal F_1=\{A,B,C\}$ and $\mathcal F_k=\{X\circ W: X\in\mathcal F_{k-1},\,W\in\mathcal F_1\}$. Trees in $\mathcal F_k$ have $5^km^{k-1}$ nodes.

\begin{lemma}[labels]
$\mathcal F_k$ has an NCA scheme with $7^km^{k-1}$ labels.
\end{lemma}
\begin{proof}
For $k=1$ use the labels above, with decoder $D$. All three roots have label 0. For $k>1$, a node in copy $i$ of the segment of $t$ gets $(a,i,w)$, where $a$ is the label of $t$ in the scheme for $\mathcal F_{k-1}$, with decoder $D'$, and $w$ is the label inside $W$. For $(a,i,w)$ and $(b,j,w')$ the decoder answers:
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\topsep}{0pt}
\item $a=b$ and $i=j$: $(a,i,D(w,w'))$. If $a=b$ and $i\ne j$: $(a,\min(i,j),0)$.
\item $a\ne b$ and $c=D'(a,b)$: $(a,i,0)$ if $c=a$, $(b,j,0)$ if $c=b$, and $(c,m,0)$ otherwise.
\end{itemize}
Each case is read off the definition of $X\circ W$.
\end{proof}

\begin{theorem}\label{lower}
Every universal tree for $\mathcal F_k$ has at least $8^k(m-5)^{k-1}$ nodes, for $m>5$.
\end{theorem}
This gives Theorem \ref{main}: take $m=318$ and let $k\to\infty$. The trees have $n=5^km^{k-1}$ nodes. Since $\log(7m)/\log(5m)<1.0457$, the scheme uses $O(n^{1.046})$ labels. Since $\log(8(m-5))/\log(5m)>1.0616$, every universal tree has $\Omega(n^{1.061})$ nodes.

\textbf{Closed nodes.} Fix a forest $H$ and $W\in\mathcal F_1$. Go through $H$ from the leaves up. At $v$, let $r(v)$ be the largest of: 1, if $W\inn H_v$; and $g(c)+[\,W\inn H_v\setminus H_c\,]$ over the children $c$ of $v$. The bracket is 1 if true and 0 if false; an empty maximum is 0. If $r(v)\ge m$, call $v$ \emph{closed} and set $g(v)=0$. Otherwise set $g(v)=r(v)$. Since $g\le m-1$, a closed node has $r(v)=m$. Let $U_W$ be the forest of closed nodes, with the ancestor order of $H$.

\begin{lemma}[contraction]\label{contr}
If $X\circ W\inn H$, then $X\inn U_W$.
\end{lemma}
\begin{proof}
For a node $t$ of $X$, let $p_1,\dots,p_m$ be the images in $H$ of the copy roots in its segment, from top to bottom. We claim that the path from $p_m$ up to $p_1$ has a closed node. If not, $g=r$ on this path and $g$ never decreases going up. At $p_m$ it is at least 1, by the last copy. At $p_i$ with $i<m$, let $c$ be the child towards $p_{i+1}$. All of copy $i$ lies in $H_{p_i}\setminus H_c$, because its nodes have NCA $p_i$ with $p_{i+1}$. So the value grows by at least 1 there, and $r(p_1)\ge m$, a contradiction.

Let $f(t)$ be the lowest closed node at or above $p_m=:e_t$. It lies between $e_t$ and $p_1$. If $s$ is a proper ancestor of $t$ in $X$, then $p_1$ of $t$, and so $f(t)$, is strictly below $e_s$, while $f(s)$ is at or above $e_s$. So $f(s)$ is a proper ancestor of $f(t)$. If $t,t'$ are not ancestors of each other and $s=\nca(t,t')$, then any node in the segment of $t$ and any node in the segment of $t'$ have the root of the last copy of $s$ as their NCA in $X\circ W$. So the images of their first copy roots have NCA $e_s$ in $H$, and both lie strictly below $e_s$. Since $f(t)$ and $f(t')$ lie at or below these images, their NCA in $H$ is also $e_s$. Their NCA in $U_W$ is the lowest closed node at or above $e_s$, which is $f(s)$.
\end{proof}

\begin{lemma}[counting]\label{count}
Let $K_W=|U_W|$. Then $\sum_W y_WK_W\le |H|/(m-5)$.
\end{lemma}
\begin{proof}
From a closed node $v$ of $W$, walk down, always to a child that attains $r$, and stop at the first node where $r=1$. Every node after $v$ has $g=r\geq 1$, so it is not closed. The value drops from $m$ to 1 in steps of at most 1, so exactly $m-1$ steps $u\to c$ have $W\inn H_u\setminus H_c$. Call these \emph{good}. For one $W$, the walks are disjoint: if two met, the lower closed node would lie inside the walk of the upper one.

So there are $K_W(m-1)$ good steps for $W$, and at most one leaves each node of $H$. Call a child $c$ of $u$ \emph{active} if $H_c$ meets a walk of any of the three trees.

\emph{Nodes with one active child $c$.} All good steps from $u$ go to $c$, so the trees $W$ having one all embed in $R_u=H_u\setminus H_c$. By Lemma \ref{weights} their weight is at most $|R_u|$. The sets $R_u$ are disjoint, since $R_u\setminus\{u\}$ meets no walk and so has no node with an active child. In total this gives at most $|H|$.

\emph{Nodes with two or more active children.} There are at most $\sum_WK_W$ of them, since each walk has one bottom end, and a forest has fewer branching nodes than leaves. Each contributes weight at most $3+3+2=8$. All weights are at least 2, so this gives at most $8\sum_WK_W\le4\sum_Wy_WK_W$.

Together, $(m-1)\sum_Wy_WK_W\le|H|+4\sum_Wy_WK_W$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{lower}]
Give $X\circ W$ the weight $y_Xy_W$. We show by induction on $k$ that in every forest $H$, the trees of $\mathcal F_k$ that embed have total weight at most $|H|/(m-5)^{k-1}$. For $k=1$ this is Lemma \ref{weights}. For $k>1$ fix $W$. By Lemma \ref{contr} and induction in $U_W$, the trees $X\circ W$ that embed have weight at most $y_WK_W/(m-5)^{k-2}$. Sum over $W$ and use Lemma \ref{count}. In a universal tree all of $\mathcal F_k$ embeds, and its total weight is $(3+3+2)^k=8^k$.
\end{proof}

\textbf{What this answers.} Kuhn, Panagiotou and Su \cite[Section 5]{KPS} ask whether every NCA labeling scheme for a given tree family can be turned into an equivalent one that comes from a universal tree. For $\mathcal F_k$ it cannot: $1.046\log n+O(1)$ bits are enough, and universal trees need $1.061\log n-O(1)$. For $A,B,C$ alone the gap is 7 labels against 8, which is 3 bits in both cases. For the family of all $n$-node trees the question stays open beyond small $n$.

\textbf{Remark.} The argument works for any finite family with a scheme with $s$ labels and a common root label, and weights $y_W>0$ that satisfy Lemma \ref{weights} with total $Y>s$. It gives a polynomial gap. The largest such $Y$ is the value of a linear program. Among all families of 5-node trees, the best ratio $Y/s$ found by computer is $8/7$, from $A,B,C$.

\end{document}